\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\mathscr}[1]{\mathfrak{#1}}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={Relative periods of level six and Frobenius at the cusp},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Frobenius at the cusp]{Relative periods of level six and Frobenius at the cusp}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
We study three relative integrals associated with the symmetric square of a family of elliptic curves. After division by the square of the holomorphic period, each integral admits a Frobenius correction with integral coefficients through degree $p^2-1$. A second reduction using the Cartier operator gives a two-digit congruence for the coefficients of the weight-four forms at every index. The proof of the three-digit congruence transfers a weight-three congruence to three meromorphic forms of weight four. The initial terms of the correction determine the particular solution of a Picard--Fuchs equation in characteristic $p$. A period of the same family also gives the frequency ratio of a timelike geodesic in Schwarzschild spacetime. Two points above the same parameter value illustrate why the choice of branch matters.
\end{abstract}
\maketitle
\section{The arithmetic statement}
Let $q=e^{2\pi i\tau}$, $\theta=q\partial_q$ and $\eta_j=\eta(j\tau)$, where $\eta$ is the Dedekind eta function. Fix the series of Zagier's row C \cite[\S{}8.7]{beu}
\[
 z=\left(\frac{\eta_6^2\eta_1}{\eta_2^2\eta_3}\right)^4
   =q-4q^2+10q^3+\cdots,\qquad
 A=\frac{\eta_3\eta_2^6}{\eta_1^3\eta_6^2}=1+3q+3q^2+\cdots .
\]
We also write $A$ for the period as a function of $z$. Set
\[
 D=z(1-z)(1-9z),\quad R_0=1-9z^2,\quad R_4=1-2z+9z^2,\quad
 R_{36}=1-18z+9z^2 .
\]
For $\{r,j,k\}=\{0,4,36\}$ define
\[
 f_r=\frac{R_jR_k}{R_r^2},\qquad
 M_r=D A^4 f_r=\sum_{n\ge1}d_{r,n}q^n,\qquad
 I_r=288\sum_{n\ge1}\frac{d_{r,n}}{n^3}q^n.
\]
The $M_r$ are meromorphic forms of weight four on $\Gamma_0(6)$ with integral coefficients, since the normalized eta products are products of integral series with constant term one and $R_r(0)=1$. We always list the rows in the order $0,4,36$. For each prime $p\ge5$ set $\chi=(\psi(p),1,\psi(p))$ with $\psi(n)=(\frac n3)$.
\begin{thm}\label{principal}
For $1\le a<p$ we have
\[
 \boxed{\ d_{r,ap}\equiv p\chi_r d_{r,a}\pmod{p^3}.\ }
\]
Equivalently, all coefficients of degree less than $p^2$ in $J_{r,p}=I_r(q)-\chi_r p^{-2}I_r(q^p)$ belong to $\Zp$.
\end{thm}
The equivalence follows by separating the degrees divisible by $p$. The statement imposes no splitting condition on $p$. Theorem~\ref{cartier} extends the congruence modulo $p^2$ to all integers $a\ge1$.

\section{From a relative integral to a meromorphic form}
On the line with coordinate $z$, remove $0,1,1/9,\infty$ and consider
\[
 E_z:\quad w^2=(-z+(1-z)y)\big(-z+(1-5z)y-4zy^2\big),\qquad
 \omega=dy/w .
\]
This curve is a model for the family associated with the \emph{sunset} diagram \cite{bv,bkv}. Indeed, substituting $v=X+Y$ into $XY-z(1+X+Y)(XY+X+Y)=0$, the discriminant in $X$ divided by $v^4$ is the right-hand side for $y=1/v$. The discriminant of the cubic in $y$ is $16 z^4(z-1)(9z-1)$.

The period and the parameter satisfy the equations \cite[\S{}8.7]{beu}
\[
 (D A')'+(9z-3)A=0,\qquad \theta z=D A^2,\qquad
 A(z)=\sum_{n\ge0}\sum_{j=0}^n\binom nj^2\binom{2j}j z^n.
\]
A prime denotes differentiation with respect to $z$. To check the first equation on the fibre, apply the operator to $dy/w$ to obtain $d_y(N/w^3)$ with
\begin{align*}
 N={}&-z(3z-1)y+(-18z^2+5z-1)y^2\\
 &+(-27z^2-2z+1)y^3-2(6z^2+3z-1)y^4 .
\end{align*}
Let $B=A\log q$, so that $AB'-A'B=1/D$. Near zero put
\[
 G_r(z)=144\int_0^z f_r(s)[A(s)B(z)-B(s)A(z)]^2\,ds .
 \tag{1}
\]
The integral converges since at the initial endpoint the integrand grows at most as the square of a logarithm. We fix a branch and a path. The connection of \cite[\S{}3]{PG07} has coefficients in $\operatorname{Sym}^2 H^1_{\rm dR}(E_z)$ and form $f_r\omega^2\,dz$. The tensor $\omega^2$ is realized by the exterior product of the forms on two copies of the fibre. Along a path truncated before the cusp, transporting two cycles gives a relative chain. Passing to the limit in the convergent integral gives (1). Expanding the square gives these integrals and periods of the terminal fibre.

Dividing (1) by $A(z)^2$ and changing from $s$ to $q(s)$ gives
\[
 \frac{G_r(z)}{A(z)^2}=144\int_0^q M_r(u)\log^2(q/u)\,\frac{du}{u}
 =I_r(q).
 \tag{2}
\]
The last equality uses $\int_0^1 v^{n-1}\log^2v\,dv=2/n^3$. The value of (1) depends essentially on the endpoint, unlike that of a closed period.

At a root $\alpha$ of $R_r$, the coefficient of $(z-\alpha)^{-2}$ in $f_r$ is $R_j(\alpha)R_k(\alpha)/R'_r(\alpha)^2\ne0$. In a horizontal basis the residue of $f_r\omega^2\,dz$ contains twice this number as the coefficient of $\omega\nabla_z\omega$. The two sections $\omega,\nabla_z\omega$ are independent since their Wronskian is proportional to $1/D$. Consequently the three extensions have nonzero classes with distinct residue supports.

\section{The two recurrences and their companion solutions}
Let $(a_r,b_r,c_r)=(10,3,9),(7,2,-8),(-17,-6,72)$. In each row take the two solutions $U_0=1,U_1=b_r$ and $W_0=0,W_1=1$ of
\[
 n^2Y_n=(a_r n(n-1)+b_r)Y_{n-1}-c_r(n-1)^2Y_{n-2},\qquad n\ge2 .
 \tag{3}
\]
We omit the row from the subscripts when unambiguous. For $C_n=\binom{2n}n$ introduce two pairs of series
\[
 U(t)=\sum U_nt^n,\quad W(t)=\sum W_nt^n,\qquad
 L(t)=\sum C_n U_n t^n,\quad V(t)=\sum C_n W_n t^n .
\]
Multiplying (3) by the central binomial coefficient gives the following recurrence for the coefficients of $L,V$:
\[
 n^3Y_n=2(2n-1)(a_r n(n-1)+b_r)Y_{n-1}
       -4c_r(n-1)(2n-1)(2n-3)Y_{n-2}.
 \tag{4}
\]
Comparing the two equations requires two distinct parameters,
\[
 u_r=\frac{z}{1-rz/4},\quad x=\frac{R_0^2}{D},\quad
 t_r=\frac{1}{x-r}=\frac{D}{R_r^2}.
\]
The series $u_r$ and $t_r$ start with $q+O(q^2)$. We have the identities
\begin{align}
 U(u_r)&=(1-rz/4)A,\qquad
 L(t_r)=R_r A^2,\qquad I_r=144\,V(t_r)/L(t_r).
 \tag{5}\label{eq:two}
\end{align}
The first follows from the binomial transform of row zero. One may check it by substituting $u_r$ into the differential equation of (3). The next computation verifies the other two together. Setting $\Delta=x(x-4)(x-36)$, let
\[
 \mathcal L=\Delta\partial_x^3+\tfrac32\Delta'\partial_x^2+
 (13x/4-42)\partial_x+\tfrac18 .
\]
By (4), $\mathcal L(\sqrt{t_r}\,L(t_r))=0$ and $\mathcal L(144\sqrt{t_r}\,V(t_r))=-288 t_r^{3/2}$. Let $\mathcal S$ be the monic symmetric square of the equation for $A$. With $a=D'/D$ and $b=(9z-3)/D$,
\[
 \mathcal S=\partial_z^3+3a\partial_z^2+(a'+2a^2+4b)\partial_z+2b'+4ab.
\]
Since $x'=-R_0R_4R_{36}/D^2$, the chain rule gives $\mathcal L(\sqrt D\,G)=\Delta\sqrt D\,\mathcal S G/(x')^3$. In (1) the kernel and its first derivative vanish at $s=z$, and the second derivative there equals $2/D^2$ before multiplication by $144f_r$. Hence $\mathcal S G_r=288 f_r/D^2$. Identity \eqref{eq:two} follows from (2) and uniqueness of the analytic solution with the prescribed constant term. At zero, the diagonal entry of $D^2\mathcal S$ acting on $z^n$ in degree $n-1$ is $n^3$.

\section{A block transfer lemma}
In this section $t=t(q)=q+O(q^2)$ is an integral series, and we write $t^\sigma=t(q^p)$ as a series in $t$. Since $t^\sigma\equiv t^p\bmod p$,
\[
 t^\sigma=t^p(1+pR(t)),\qquad R(t)\in t\Zp[[t]] .
\]
Let $F$ be $U$ for (3) or $L$ for (4), and let $Y$ be its companion $W$ or $V$. Write $F_{<p}=f$, $F_n=[t^n]F$. The hypotheses of the lemma are
\[
 F_{ap}\equiv F_a\bmod p^2\ (a\ge0),\qquad
 F(t)\equiv f(t)F(t^\sigma)\bmod p^2 .
 \tag{6}
\]
The linear coefficient $F_1$ is a unit for all six choices and $p\ge5$.

\begin{lem}\label{bloques}
Suppose (6) holds and $p^2W_n$ is $p$-integral for $n<p^2$. For every $\chi\in\Zp$ the following are equivalent:
\begin{align*}
 p^2Y_{ap}&\equiv\chi Y_a\bmod p^2 &&(0\le a<p),\\
 p^2Y(t)&\equiv\chi f(t)Y(t^\sigma)\bmod(p^2,t^{p^2}).
\end{align*}
Only the terms $Y_a$ for $a<p$ are needed in the substitution on the second line.
\end{lem}
\begin{proof}
For $0\le j<p$ let $F_j(T)$, with $F_j(0)=F_j$, be the local solution obtained by substituting $n=j+T$ in the recurrence, with $F_0(T)=1$, $F_{-1}(T)=0$ and steps starting at $j=1$. It belongs to $\Zp[[T]]$ since the only divisors are powers of $j+T$. Let $g=\sum_{j<p} F'_j(0)t^j$. At the start of a block $ap+j$ with $j=1$, the coefficient of $Y_{ap-1}$ contains $(ap)^2$ in (3). In (4) it contains only $ap$, but both $C_{ap-1}U_{ap-1}$ and $p^2 C_{ap-1}W_{ap-1}$ are multiples of $p$ when $a\ge1$ and $p^2W_{ap-1}$ belongs to $\Zp$. For $F$, the condition $p\mid C_{ap-1}$ suffices by the carry in the last digit. In the initial block $p^2Y_1\equiv0$.

Induction now gives, for $X=F$ or $X=p^2Y$,
\[
 X_{ap+j}\equiv X_{ap}\big(F_j(0)+ap F'_j(0)\big)\pmod{p^2}
\]
in the respective range. For $F$ this holds without an upper bound on $a$. The assertion about $Y$ requires no inversion of the first coefficient of the block and remains valid when that coefficient vanishes modulo $p$. With $\partial_{\log}=t\partial_t$, the first assumption in (6) gives
\[
 F(t)\equiv f(t)F(t^p)+p\,g(t)(\partial_{\log}F)(t^p)\pmod{p^2}.
\]
The second gives the same with $fR$ in place of $g$. Cancel $(\partial_{\log}F)(t^p)$ in $\Fp[[t]]$, where it is nonzero. Thus $g\equiv fR\bmod p$. Expanding $f(t)(t^\sigma)^a$ yields $t^{ap}(f+apg)$ modulo $p^2$. The blocks now have disjoint supports and initial coefficient one. The comparison for $p^2Y$ is therefore reversible.
\end{proof}

\section{Two quotient congruences}
For the first condition of (6) we use the congruence $U_{ap}\equiv U_a\bmod p^2$ of Straub \cite[Theorem 1.1]{str} in rows C, A and F. The sign change $(-1)^n$ in row F is preserved for odd $p$. We also have $C_{ap}\equiv C_a\bmod p^2$. Indeed, after separating multiples of $p$ in the factorials, each block of $p-1$ units contributes $(p-1)!$ modulo $p^2$ by $\sum_{j=1}^{p-1}1/j\equiv0\bmod p$.

For the second condition in rank two we use \cite[Theorem 1.4 and \S\S{}8.5, 8.7, 8.10]{beu},
\[
 U(u_r(q))\equiv U_{<p}(u_r(q))\,U(u_r(q^p))\pmod{p^2}.
\]
The three $u_r$ are Hauptmoduln for $\Gamma_0(6)$. The weight-one forms of \eqref{eq:two} are eta products of character $\psi$, with a unique simple zero at the pole of the corresponding parameter, as in the three cited rows.

In rank three we prove the following quotient congruence, also treated in the manuscript of Pineda Montoya and Men\dj{}u\v{s}i\'c \cite[\S{}3]{pm},
\[
 L(t_r(q))\equiv L_{<p}(t_r(q))\,L(t_r(q^p))\pmod{p^2}.
 \tag{7}
\]
We include the argument since we do not use the additional hypothesis in Theorem 1.13 of \cite{beu} for the third power of $p$. The full Atkin--Lehner group of level six acts on $z$ by
\[
 z\mapsto 1/(9z),\quad (1-z)/(1-9z),\quad (1-9z)/(9(1-z)).
\]
Indeed, these are the double transpositions of the four cusps, which determine the Möbius transformations. The formulas show that $t_r$ is invariant of degree four, hence a parameter on the quotient. For each of the three transformations $g$ we have $D(gz)=g'^2D(z)$ and $R_r(gz)=\pm g'R_r(z)$. Differentiating $z$ in the modular variable using $\theta z=DA^2$ shows that $\Theta=R_r A^2$ has weight two with a sign character trivial on $\Gamma_0(6)$. Its only zeros are simple at the two roots of $R_r$, where $t_r$ has double poles. The zero of $A$ at infinity compensates for the pole of $R_r$ there.

Write $t=t_r$ and form
\[
 T(Z,t)=\left(1-\frac{\Theta(p\tau)}{\Theta(\tau)}Z\right)
 \prod_{j=0}^{p-1}\left(p^2-\frac{\Theta((\tau+j)/p)}{\Theta(\tau)}Z\right)
 =\sum_i T_i(t)Z^i .
\]
Permuting the Hecke representatives \cite[Lemma 3.7]{beu} gives invariance of each $T_i$. At the cusps the ratios have no poles since $\Theta$ has order zero at each cusp. At a simple zero of $\Theta$, the coefficient $T_i$ has pole order at most $i$, while $t_r$ has a double pole. Thus the pole orders bound the degree by $\lfloor i/2\rfloor$. Cyclotomic symmetry, translation invariance and inversion of $t(q)$ give coefficients in $\mathbb Z$.

The $T_i$ with $i<p$ contain a factor $p^2$. Reducing the main product modulo $1-\zeta_p$ gives $T_{p+1}\equiv1\bmod p$ since the $p$ fractional numerators give $\Theta(q)$ and $\Theta(q^p)\equiv\Theta(q)^p$. With $T_{p+1}=1+pB$ and $Z=\Theta(q)/\Theta(q^p)$, dividing $T=0$ by $Z^p$ gives
\[
 Z\equiv-(1-pB)T_p\bmod p^2.
\]
The degree on the right is at most $p$. In degrees below $p$ the quotient on the left has the same coefficients as $L$. Its coefficient in degree $p$ is $L_p-L_1\equiv0$. This proves (7).

\section{From weight three to weight four}
Put $M=(1-z)(1-9z)A^3$ and define
\[
 E(q)=\sum_{i,j\ge1}\psi(j)i^2 q^{ij},\qquad
 B(q)=\sum_{i,j\ge1}\psi(i)i^2 q^{ij}.
\]
Here $B(q)$ denotes an Eisenstein series with its constant term removed. We use the identities of \cite[\S{}7.1]{PG07},
\begin{align*}
 g_r=u_r M,\qquad
 (g_0,g_4,g_{36})=\big(E(q)-8E(q^2),\,B(q)-B(q^2),\,E(q)+E(q^2)\big).
\end{align*}
Indeed, $M$ vanishes at the three possible poles of $u_r$. The products are holomorphic forms of weight three and character $\psi$ on $\Gamma_0(6)$. The series $E,B-1/9$ have level three. The Sturm bound $3$ at level six suffices. The terms of degrees $1,2,3$ are respectively $(1,-5,9),(1,-4,1),(1,4,9)$ in both expressions.

Let $g_r=\sum_{n\ge1}b_{r,n}q^n$. In (3) the equation for $W$ has source $t$ when written with leading term $\partial_{\log}(1-a_rt+c_rt^2)\partial_{\log}$. The Wronskian gives
\[
 \theta^2\frac{W(u_r)}{U(u_r)}=u_r M=g_r .
\]
Indeed, $\theta u_r=u_r(1-a_r u_r+c_r u_r^2)U(u_r)^2$ and $(1-a_ru_r+c_ru_r^2)U(u_r)^3=M$. The first derivative of the quotient is $u_r(1-a_ru_r+c_r u_r^2)(W'U-WU')$ with derivatives taken in $u_r$. A second derivative gives the claimed equality.

For $1\le a<p$ the divisor sums imply $b_{r,ap}\equiv\chi_r b_{r,a}\bmod p^2$. In $E$, the terms with $p\mid i$ vanish and the others acquire a factor $\psi(p)$ on incorporating $p$ into $j$. In $B$ the factor is one. The substitution $q\mapsto q^2$ preserves the argument.

\textbf{Example comparing the two weights.} For $a=1$ the divisor sums give the coefficients at indices $p$
\[
  (b_{0,p},b_{4,p},b_{36,p})
       =(\psi(p)+p^2,\ 1+\psi(p)p^2,\ \psi(p)+p^2).
\]
In row $r=4$ with $p=5$ this gives $b_{4,5}=-24$. The corresponding weight-four coefficient is $d_{4,5}=-4370$, which differs from $5$ by $-35\cdot5^3$. We pass between the two by changing coordinates and multiplying the coefficients by the central binomial coefficients.

\begin{proof}[Proof of Theorem~\ref{principal}]
Put $K_r=W(u_r)/U(u_r)=\sum b_{r,n}q^n/n^2$. Separating multiples of $p$ gives
\[
 p^2 K_r(q)\equiv\chi_r K_r(q^p)\pmod{p^2,q^{p^2}}.
\]
In this range $p^2K_r$ is integral. Since $U$ is integral and $u_r$ has an integral compositional inverse, it follows that $p^2W_n\in\Zp$ for $n<p^2$. Multiplying by $U(u_r)$ and using (6), the reverse implication of Lemma~\ref{bloques} gives the intermediate congruence
\[
 \boxed{\displaystyle p^2 W_{ap}\equiv\chi_r W_a\pmod{p^2}
 \quad (1\le a<p).} \tag{8}
\]
Multiplying by $C_{ap}\equiv C_a\bmod p^2$ gives the same congruence for $V_{ap}$. The stronger integrality hypothesis in rank three now holds. Applying the forward implication of the lemma for $t=t_r$ gives
\[
 p^2 V(t_r(q))\equiv\chi_r L_{<p}(t_r(q))\, V(t_r(q^p))
                    \pmod{p^2,q^{p^2}} .
\]
Dividing by $L(t_r(q))$ and applying (7) and \eqref{eq:two} proves $p^2 I_r(q)\equiv\chi_r I_r(q^p)\bmod(p^2,q^{p^2})$. The coefficient of degree $ap$ in the difference is $288(d_{r,ap}-p\chi_r d_{r,a})/(pa^3)$. Since $288$ is a unit, the third power follows.
\end{proof}

\section{A congruence for all indices}
The restriction $a<p$ can be removed at the cost of one digit. We transfer the extraction of multiples of $p$ to the line with coordinate $z$. The denominator of the resulting form appears to introduce as many as $p-1$ new poles. Exactness of the first reduction removes them.

\begin{thm}\label{cartier}
For the three forms of \S{}1 and every integer $a\ge1$ we have
\[
       d_{r,ap}\equiv p\chi_r d_{r,a}\pmod{p^2}.
\]
\end{thm}

\begin{proof}
Write $\mathsf U(\sum c_nq^n)=\sum c_{pn}q^n$. For differentials, apply the same rule to the coefficient of $dq/q$. Modulo $p$ this last operator is the Cartier operator $\mathsf C$. In any parameter $w$ it selects $w^{pn-1}\,dw$ and maps it to $w^{n-1}\,dw$, taking the $p$th root of each coefficient over a perfect field. We use its invariance under changes of parameter, $\mathsf C(g^p\omega)=g\mathsf C(\omega)$ and $\mathsf C(dg)=0$. For the rational differentials used here, invariance also follows by decomposing the form into an exact differential and a multiple of $w^{p-1}dw$ by a $p$th power and using $\mathsf C(dw/w)=dw/w$. To verify the last identity, write a formal unit as a product of factors $1-cq^j$ and expand their logarithmic derivatives.

Let $H(z)=\sum_{j<p}U_{0,j}z^j$ and $\rho=f_r H^2\,dz$. By (6) in row zero and $\theta z=DA^2$,
\[
 M_r(q)\frac{dq}{q}=A(q)^2 f_r(z)\,dz
       \equiv A(q^p)^2\rho\pmod{p^2}.
\]
In particular, $\mathsf U(M_r\,dq/q)\equiv A(q)^2\mathsf U(\rho)\bmod p^2$. Over $\Fp$ the coefficient of $\rho$ has polynomial part of degree at most $2p-2$ and poles of order at most two at the two simple roots of $R_r$. By partial fractions $\mathsf C(\rho)$ has the form $B(z)\,dz/R_r(z)$ with $\deg B\le2$. Indeed, double poles with zero residue are exact, and only the monomial of degree $p-1$ survives from the polynomial part. Theorem~\ref{principal} makes the coefficients of degrees $1,\dots,p-1$ in $\mathsf U(M_r)$ vanish modulo $p$. Thus $\mathsf C(\rho)$ vanishes at $z=0$ to order at least $p-1$. Since $p\ge5$, we conclude that $\mathsf C(\rho)=0$.

In characteristic zero we may write
\[
             \rho=dF+p\gamma ,
\]
where $F$ is rational and $p$-integral, with polynomial part of degree $\le2p-1$ and at most simple poles at the roots of $R_r$. The differential $\gamma$ is a sum of simple fractions $c_\alpha\,dz/(z-\alpha)$ with $c_\alpha$ integral in an unramified extension. To see this, take partial fractions over that extension. The roots of $R_r$ are distinct modulo $p$. Vanishing under Cartier implies that the residues and the coefficient of $z^{p-1}\,dz$ are multiples of $p$. That monomial is the only one requiring division by $p$ when integrating the polynomial part. Set the polynomial integration constant to zero so that $F$ and $\gamma$ descend to $\mathbb Q_p$.

The equality $\mathsf U(dF)=p\,d(\mathsf U F)$ is exact in the coordinate $q$. After reduction, set $G=\mathsf U(F(z(q)))\bmod p$. The identity $A=H A^p$ modulo $p$ gives
\[
       G=D\,\frac{\mathsf C\big(F\,dz/(D H^2)\big)}{dz}.
\]
In particular $G$ is rational in $z$. The same formula with $F=1$ gives $\mathsf C(dz/(D H^2))=dz/D$.

We determine the poles of $G$. The polynomial $H$ has degree $p-1$ and simple roots, none on $D=0$. Indeed, $(D H')'+(9z-3)H=0$ modulo $p$ by $A=H A^p$. In the highest degree $j$ the equation requires $9(j+1)^2=0$. At a simple zero of $D$, a vanishing order $i$ with $1\le i<p$ would require $D'i^2=0$, and at a regular point the second derivative term likewise excludes $2\le i<p$. If $H(\alpha)=0$ and $R_r(\alpha)\ne0$, then $dF=f_rH^2\,dz$ modulo $p$ implies $F-F(\alpha)=O((z-\alpha)^3)$. The formula with $F=1$ then removes this pole of $G$ after separating the local constant $F(\alpha)$. At the roots of $D$ the outer factor $D$ cancels any simple pole. At a root of $R_r$, even when $H$ vanishes there, the pole order is at most three before applying Cartier and at most one afterwards. Finally $F/(D H^2)=O(z^{-2})$ at infinity, so the differential is regular there. Cartier preserves regularity and therefore $G=O(z)$.

Consequently, modulo $p$,
\[
 \frac{\mathsf U(M_r)-p\chi_r M_r}{p A^2}\,\frac{dq}{q}
            =dG+\mathsf C(\gamma)-\chi_r f_r\,dz.
\]
The right-hand side is $B_1(z)\,dz/R_r^2$ with $\deg B_1\le4$. Theorem~\ref{principal} gives vanishing order at least $p-1$ at zero. This suffices for $p\ge7$. For $p=5$ include the index $a=5$. Truncating the product of \S{}1 before $q^{26}$ gives, in row order,
\[
  (d_{r,5})_r\equiv(0,0,0)\pmod5,\qquad
  (d_{r,25})_r\equiv(60650,56275,6275)\pmod{5^7}.
\]
At this precision it suffices to use $\eta_j/q^{j/24}=\prod_{1\le i\le25/j}(1-q^{ij})$ in $q$. The last three residues are multiples of $25$, so here too $B_1$ has order at least five. Hence $B_1=0$, proving the claim.
\end{proof}

\textbf{Precision and arithmetic verification.}
The extra digit comes from the third integration in (2). The proof avoids division by $U_a$ or $W_a$, which may vanish modulo $p$. In Theorem~\ref{principal}, the bound $p^2$ arises when bounding the denominators of the weight-three integral. In degree $p^2$ higher powers can already occur in those denominators.

The program \texttt{verificar.py} constructs $M_r$ from the eta products using integer arithmetic and obtains $W_n$ independently in $\mathbb Q$. Both congruences were checked in all three rows for each $1\le a<p$ at the nine primes from $5$ to $31$. This gives $438$ comparisons per formula. The last column shows that the exponent three in the theorem cannot be increased uniformly.
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$r$ & $d_{r,1}$ & $d_{r,2}$ & $d_{r,3}$ & $d_{r,4}$ & $d_{r,5}$ &
$(d_{r,7}-7\chi_r)/7^3\bmod7$\\
\midrule
0 &1&$-22$&189&$-1556$&12870&3\\
4 &1&$-16$&3&768&$-4370$&2\\
36&1&32&675&12160&201870&3\\
\bottomrule
\end{tabular}
\end{center}

\section{Formal Frobenius of the extension at the cusp}
In characteristic zero consider the basis $e_0=\omega/A$, $e_1=\nabla_\theta e_0$ on the formal disc at the cusp. The normalized periods are $1,\log q$, so $\nabla_\theta e_1=0$. Also $\langle e_0,e_1\rangle=D\langle\omega,\nabla_z\omega\rangle$ is a nonzero constant. Adjoin to the symmetric square a generator $e$ with
\[
 \nabla_\theta e=-144 M_r e_0^2.
\]
This corresponds to the form $144 f_r\omega^2 dz$ in \S{}2 since $\theta z=DA^2$. This fixes the scale of the generator on the quotient line.

Take the lift $\phi(q)=q^p$ and in this basis fix $\Phi(e_0)=p e_0$, $\Phi(e_1)=e_1$, extending the action to the symmetric square. These formulas satisfy $\nabla_\theta\Phi=p\Phi\nabla_\theta$. On the quotient choose the action by $\alpha=p^2\chi_r$ so that the transported term is the one in Theorem~\ref{principal}. Extend $\Phi$ by semilinearity with respect to $q\mapsto q^p$. This is a local choice without any assumption of global compatibility.
\begin{thm}\label{local}
With these choices there is a unique horizontal extension of Frobenius over $\mathbb Q_p[[q]]$ of the form
\[
 \Phi(e)=\alpha(e+u e_0^2+v e_0e_1+w e_1^2),\qquad w(0)=0 .
\]
We have $w=J_{r,p}$, $v=-\theta w$, $u=\theta^2w/2$. The three normalized coefficients are integral in degrees below $p^2$.
\end{thm}
\begin{proof}
Horizontality requires
\[
 \theta u=144(M_r-p\chi_r M_r(q^p)),\qquad
 \theta v=-2u,\qquad \theta w=-v .
\]
Hence $\theta^3w=288(M_r-p\chi_r M_r(q^p))$. We obtain $J_{r,p}$ because $\theta^3$ introduces a factor $p^3$ on passing to the argument $q^p$. The kernel of $\theta^3$ on formal series in characteristic zero consists of constants. Theorem~\ref{principal} gives the required integrality.
\end{proof}

\markbox{\textbf{What the proof determines.} The condition $w(0)=0$ is a local choice. Without it an arbitrary constant may be added to $w$. The construction does not identify this choice with transport from a global Frobenius structure. Joint integrality of $u,v,w$ has been proved through degree $p^2-1$. Theorem~\ref{cartier} controls two digits for every index. Greater precision would be needed to deduce integrality without truncation.}

A change of the form $\Phi(e_0)=p e_0+\lambda e_1$, $\Phi(e_1)=e_1$ with $\lambda$ constant also preserves horizontality of the pure part. In the extension equation it changes only terms containing $M_r(q^p)$. With $w(0)=0$, the series $w$ in degrees below $p$ therefore remains unchanged.

\section{Recovering the particular part}
With $h=(p-1)/2$ define $P_{0,p}\in\Fp[x]$ by
\[
 \mathcal L P_{0,p}=-288\sum_r\chi_r(x-r)^{h-1},
 \qquad\deg P_{0,p}<h.
 \tag{9}
\]
The diagonal $(j+1/2)^3$ of $\mathcal L x^j$ is invertible in that range. The solution is given by the formula of \cite[\S{}2]{PG07}, whose derivation we recall:
\[
 P_{0,p}=144\sum_r\chi_r\sum_{n=1}^{h}
              C_n W_{r,n}(x-r)^{h-n}\pmod p .
\]
In the equation for $144\sqrt{t_r}V(t_r)$ in \S{}3, multiply the solution by $(x-r)^{p/2}$ and take its polynomial part at infinity. Positive-order derivatives of the factor contribute a multiple of $p$. Only coefficients of index less than $p$ are needed, and negative powers do not contribute to nonnegative degrees. This gives (9).

\begin{cor}
As series in $q$ we have the comparison
\[
 \boxed{D^hP_{0,p}(R_0^2/D)
   \equiv A^2\sum_r\chi_r J_{r,p}(q)\pmod{p,q^p}.}
 \tag{10}
\]
The congruence determines the polynomial without evaluating any of the integrals at a $p$-adic unit.
\end{cor}
\begin{proof}
For row $r$, the summand indexed by $n$ in the preceding sum, without the factor $144\chi_r C_n W_{r,n}$, becomes $R_r^{p-1}t_r^n$ after multiplication by $D^h$. If $h<n<p$, then $p\mid C_n$ and $W_{r,n}$ is $p$-integral, so we may extend to $p-1$. Since $t_r$ starts with $q$, we may write the result as the truncation before degree $p$ of
\[
 144 R_r^{p-1}V(t_r)= R_r^p A^2 I_r.
\]
Here $R_r^p\equiv1\bmod(p,q^p)$ and $J_{r,p}-I_r$ starts in degree $p$. Uniqueness follows since $D^h x^j$ has leading monomial $q^{h-j}$.
\end{proof}
This also identifies the digits in degrees $h+1,\ldots,p-1$, which triangular interpolation does not require. For the full polynomial of \cite{PG02} one must also add $\kappa_p\mathcal H_p$, with
\[
 \kappa_p=4\sum_{j\le\lfloor p/3\rfloor,\ j\ge1}j^{-2},\qquad
 \mathcal H_p=\sum_{n=0}^h C_n U_{0,n}x^{h-n}.
\]
By the same argument $D^h\mathcal H_p\equiv A^2\bmod(p,q^p)$. Thus the homogeneous term prescribes exactly the combined constant that (10) set equal to zero. Its value does not follow from horizontality.

\section{A period of a timelike Schwarzschild orbit}
We now consider the real realization. We take $G=c=1$, a central mass $M$ and a test particle, neglecting radiation reaction. For eccentricity $0<e<1$ and dimensionless semilatus rectum $\ell>6+2e$, the radius is $\ell M/(1+e\cos\chi)$. The symbol $\chi$ now denotes the relativistic anomaly. By the geodesic equations \cite[Eqs. (5), (8)--(10), (15)--(17)]{wei},
\[
 \frac{d\varphi}{d\chi}=\sqrt{\frac{\ell}{\ell-6-2e\cos\chi}},\qquad
 \frac{\Omega_\varphi}{\Omega_r}=\frac{\Phi}{2\pi}
 =\sqrt{\frac{\ell}{\ell-6+2e}}\,\frac{2K(m)}{\pi},
 \quad m=\frac{4e}{\ell-6+2e}.
\]
Here $\Phi$ is the angle accumulated over one radial cycle and $K(m)=\int_0^{\pi/2}(1-m\sin^2 u)^{-1/2}\,du$ takes the elliptic parameter as its argument, rather than its square root. The last equality follows by integrating in $\chi$ with the half-angle substitution.

On the interval $0<z<1/9$ let
\[
 \delta=\sqrt{(1-z)(1-9z)},\qquad
 y_0=\frac z{1-z},\quad y_1=\frac{1-5z-\delta}{8z},\quad
 y_2=\frac{1-5z+\delta}{8z}.
\]
These are the roots of the cubic in \S{}2 in increasing order. If $S=1-6z-3z^2+(1-z)\delta$, then
\[
 m(z)=\frac{y_1-y_0}{y_2-y_0}=\frac{64z^3}{S^2},\qquad
 4z(1-z)(y_2-y_0)=S/2.
\]
The substitution $y=y_0+(y_1-y_0)\sin^2 u$ gives, on taking the absolute value of the period along this cut,
\[
 A(z)=\frac{2K(m(z))}{\pi\sqrt{S/2}} .
\]
To check the normalization, take $z\to0$. Then $S\to2$ and the period is analytic with value one. The equation of \S{}2 has a unique analytic solution with this value.

\begin{cor}
For $\ell=6-2e+4e/m(z)$, the corresponding family of orbits satisfies
\[
 \left(\frac{\Omega_\varphi}{\Omega_r}\right)^2
 =\frac{\ell\,S}{2(\ell-6+2e)}\,A(z)^2.
\]
In particular, if $z=1/10$ and $e=1/4$, we obtain
\[
 (y_0,y_1,y_2)=(1/9,1/4,1),\quad m=5/32,\quad
 \ell=119/10,\qquad
 \boxed{\left(\frac{\Omega_\varphi}{\Omega_r}\right)^2
             =\frac{119}{200}A(1/10)^2.}
\]
\end{cor}
This family consists of bound timelike orbits. The inversion of the frequency ratio and the isofrequency problem are studied in \cite{PG13}. The null scattering arcs studied in \cite{PG01,PG02} arise in a different physical problem.

\section{A mode frequency and two branches of the relative period}
In this approximation the harmonics of the gravitational-wave source have frequencies $\omega_{nm}=n\Omega_r+m\Omega_\varphi$, as in \cite[Eq. (2)]{kkt}. Here the index $m$ is an integer. The time scale requires an additional integral. In Schwarzschild time,
\[
 \frac{T_r}{M}=\int_0^{2\pi}
 \frac{\ell^2\sqrt{(\ell-2)^2-4e^2}\,d\chi}
 {(1+e\cos\chi)^2(\ell-2-2e\cos\chi)\sqrt{\ell-6-2e\cos\chi}} .
\]
With $\Omega_r=2\pi/T_r$ and $\Omega_\varphi=\Phi/T_r$ the orbit of \S{}10 gives the following values.
\begin{center}
\begin{tabular}{lr@{\hspace{9mm}}lr}
\toprule
$A(1/10)$ & $1.843638305543$ & $T_r/M$ & $395.192985026068$\\
$\Omega_\varphi/\Omega_r$ & $1.422113325298$ & $M\Omega_r$ & $0.015899030462$\\
$\Phi-2\pi$ & $2.652216243479$ & $M\Omega_\varphi$ & $0.022610223079$\\
\bottomrule
\end{tabular}
\end{center}
The mode $n=-1,m=2$ has $M\omega_{-1,2}=0.029321415696$. The table gives the precession in radians per radial cycle. Computing an amplitude also requires solving the perturbation problem with specified radiation conditions. Agreement of the homogeneous periods does not identify $G_r$ with a correction to the gravitational flux.

\textbf{Checking the branch.} The argument $x=8281/90$ corresponds both to $z_0=1/81$ and to $z_1=1/10$, interchanged by $z\mapsto(1-9z)/(9-9z)$. Between them lies the zero $z_*=1-2\sqrt2/3$ of $R_{36}$, where $x'=0$. For $r=4$ the form in (1) is regular along this entire path. To calculate it directly one may use
\[
 \log q(z)=-\frac{\pi}{3}\frac{K(1-m(z))}{K(m(z))}.
\]
Indeed, the complementary solution divided by the first is affine in $B/A$. The asymptotic equivalence $K(1-m)=\log(4/\sqrt m)+o(1)$, together with $m(z)\sim16z^3$, fixes its slope and constant.

Continuation along the real interval gives two different values,
\[
 \frac{G_4(z_0)}{A(z_0)^2}=3.646901938303\ldots,\qquad
 \frac{G_4(z_1)}{A(z_1)^2}=39.830285508656\ldots .
\]
The series of \S{}3 in $t_4=90/7921$ centred at infinity gives the first value. Evaluating it without accounting for passage through the branch point would miss the orbital branch. The same algebraic coordinate can thus serve for the finite calculation in \S{}9 and require additional information in the real integral.

\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(128,29)
\put(8,5){\vector(1,0){111}}
\put(8,5){\vector(0,1){23}}
\put(120,4.3){\scriptsize $z$}
\put(0,5.4){\scriptsize $36$}
\put(0,25){\scriptsize $x$}
\put(0,17.2){\scriptsize $d$}
\put(8,18){\color{gray}\line(1,0){100}}
\put(20.346,5){\color{gray}\line(0,1){13}}
\put(108,5){\color{gray}\line(0,1){13}}
\put(20.346,1.3){\makebox(0,0){\scriptsize $1/81$}}
\put(65.191,1.3){\makebox(0,0){\scriptsize $z_*$}}
\put(108,1.3){\makebox(0,0){\scriptsize $1/10$}}
\put(65,22.3){\makebox(0,0){\footnotesize $x(z)=R_0^2/D,\quad d=8281/90$}}
\linethickness{0.4mm}
\qbezier(17.000,24.920)(18.175,21.657)(19.350,19.628)
\qbezier(19.350,19.628)(20.525,17.570)(21.700,16.171)
\qbezier(21.700,16.171)(22.875,14.760)(24.050,13.743)
\qbezier(24.050,13.743)(25.225,12.721)(26.400,11.952)
\qbezier(26.400,11.952)(27.575,11.180)(28.750,10.581)
\qbezier(28.750,10.581)(29.925,9.981)(31.100,9.505)
\qbezier(31.100,9.505)(32.275,9.027)(33.450,8.642)
\qbezier(33.450,8.642)(34.625,8.255)(35.800,7.939)
\qbezier(35.800,7.939)(36.975,7.622)(38.150,7.360)
\qbezier(38.150,7.360)(39.325,7.098)(40.500,6.880)
\qbezier(40.500,6.880)(41.675,6.662)(42.850,6.480)
\qbezier(42.850,6.480)(44.025,6.297)(45.200,6.145)
\qbezier(45.200,6.145)(46.375,5.993)(47.550,5.866)
\qbezier(47.550,5.866)(48.725,5.740)(49.900,5.635)
\qbezier(49.900,5.635)(51.075,5.531)(52.250,5.446)
\qbezier(52.250,5.446)(53.425,5.361)(54.600,5.294)
\qbezier(54.600,5.294)(55.775,5.227)(56.950,5.176)
\qbezier(56.950,5.176)(58.125,5.125)(59.300,5.089)
\qbezier(59.300,5.089)(60.475,5.053)(61.650,5.032)
\qbezier(61.650,5.032)(62.825,5.011)(64.000,5.004)
\qbezier(64.000,5.004)(65.175,4.996)(66.350,5.003)
\qbezier(66.350,5.003)(67.525,5.010)(68.700,5.032)
\qbezier(68.700,5.032)(69.875,5.053)(71.050,5.089)
\qbezier(71.050,5.089)(72.225,5.125)(73.400,5.178)
\qbezier(73.400,5.178)(74.575,5.230)(75.750,5.299)
\qbezier(75.750,5.299)(76.925,5.368)(78.100,5.457)
\qbezier(78.100,5.457)(79.275,5.545)(80.450,5.655)
\qbezier(80.450,5.655)(81.625,5.765)(82.800,5.899)
\qbezier(82.800,5.899)(83.975,6.034)(85.150,6.198)
\qbezier(85.150,6.198)(86.325,6.362)(87.500,6.560)
\qbezier(87.500,6.560)(88.675,6.759)(89.850,7.000)
\qbezier(89.850,7.000)(91.025,7.242)(92.200,7.537)
\qbezier(92.200,7.537)(93.375,7.831)(94.550,8.195)
\qbezier(94.550,8.195)(95.725,8.558)(96.900,9.013)
\qbezier(96.900,9.013)(98.075,9.466)(99.250,10.044)
\qbezier(99.250,10.044)(100.425,10.620)(101.600,11.374)
\qbezier(101.600,11.374)(102.775,12.124)(103.950,13.139)
\qbezier(103.950,13.139)(105.125,14.147)(106.300,15.577)
\qbezier(106.300,15.577)(107.475,16.992)(108.650,19.139)
\qbezier(108.650,19.139)(109.825,21.245)(111.000,24.799)
\put(20.346,18){\circle*{1.5}}
\put(65.191,5){\circle*{1.5}}
\put(108,18){\circle*{1.5}}
\end{picture}
\end{center}

\section{Verification, background and open questions}
The command \texttt{python verificar.py} requires \texttt{mpmath} and writes \texttt{control.json}. The arithmetic check in \S{}7 uses exact integers and fractions. For the real calculation we used 75 decimal digits of working precision. We independently integrated the equations for $\varphi$ and for time, and compared the frequency ratio with the Legendre period and the series of $A$ through degree 1600.

For the second value of $G_4/A^2$ we calculated integral (1) using the complementary coordinate of \S{}11 and independently solved the equation
\[
 R_4^2 D^2\mathcal S G_4=288R_0R_{36},\qquad G_4(0)=0
\]
by recurrence through degree 1600. For the first value we compared this recurrence with $144 V/L$ through index 240. The absolute differences in both tests were below $10^{-62}$. These are numerical checks without interval certification.

Level-six geometry and Eichler integrals of symmetric powers appear in \cite{bv,bkv}. Congruences for meromorphic forms with poles at complex multiplication points have precedents in \cite{als,bord}. Our proof uses the explicit passage from (3) to (4) with two modular coordinates and requires no Frobenius computation in the fibres over the poles. Passing from a formal comparison to boundedness of entire columns leads to the problem studied in a different setting in \cite{PG24}.

\textbf{Conjecture at all heights.} We conjecture that for every $a\ge1$ one has
\[
 d_{r,ap}-p\chi_r d_{r,a}\equiv0\pmod{p^{3(1+v_p(a))}}.
\]
This is equivalent to integrality of $J_{r,p}$ in all degrees. The program \texttt{alturas.py} checks the $3984$ cases with $ap\le1024$ and $p\ge5$. Of these, $1800$ lie outside the range of Theorem \ref{principal}, where Theorem~\ref{cartier} assures only divisibility by $p^2$. None of the proofs uses this conjecture.

\markbox{\textbf{Open question.} It remains to determine whether there is a global normalization whose combined constant term is $\kappa_p$ and to control the denominators from index $p^2$ onward. Comparison of coefficients at a cusp does not justify specializing a series outside its disc of convergence.}

{\small
\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935048}{10.5281/zenodo.25935048}. The archive README lists the scripts and gives the commands for reproducing the checks.

}
\end{document}